\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[a4paper,left=28mm,right=28mm,top=25.5mm,bottom=26mm,
            headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr,enumitem,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143547}
\definecolor{accent}{HTML}{155958}
\definecolor{second}{HTML}{803D23}
\newcommand{\paperauthor}{Luca Pezzullo}
\newcommand{\paperaffiliation}{University of Padova, Italy}
\newcommand{\paperemail}{luca.pezzullo@unipd.it}
\newcommand{\paperdate}{16 December 2026}
\date{\paperdate}
\author{\paperauthor\\\paperaffiliation\\\href{mailto:\paperemail}{\paperemail}}
\hypersetup{pdfauthor={\paperauthor},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,
  pdftitle={A compactly generated, topologically simple locally compact group with a dense normal subgroup of index three},
  pdfsubject={A proposed solution to Problem 19.73 of the Kourovka Notebook},
  pdfkeywords={locally compact groups, topological simplicity, free pro-p groups, abstract commensurators, dense normal subgroups},
  pdflang={en-GB},pdfdisplaydoctitle=true}
\setlist[enumerate]{leftmargin=1.65em,itemsep=.25em,topsep=.35em}
\newtheorem{teo}{Theorem}[section]
\newtheorem{lem}[teo]{Lemma}
\newtheorem{prop}[teo]{Proposition}
\newtheorem{cor}[teo]{Corollary}
\newtheorem*{mainthm}{Main theorem}
\numberwithin{equation}{section}
\DeclareMathOperator{\Comm}{Comm}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\FF}{\mathbb{F}_3}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\cyc}[1]{\langle #1\rangle}
\newcommand{\fncl}[2]{\langle\!\langle #1\rangle\!\rangle_{#2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\mH}{\mathcal H}
\newcommand{\mD}{\mathcal D}
\newcommand{\Aalt}{\operatorname{Alt}(5)}
\newcommand{\cl}{\overline}
\newcommand{\Fhat}{\widehat F_{\,3}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{doi:#1}}}}
\newcommand{\pstep}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\begin{document}
\renewcommand{\refname}{References}
\renewcommand{\figurename}{Figure}
\renewcommand{\proofname}{Proof}
\thispagestyle{plain}
\begingroup\centering
  {\fontsize{18.1}{21.6}\selectfont\bfseries A compactly generated, topologically simple\\locally compact group with a dense normal\\subgroup of index three\par}
  \vspace{.52em}
  {\large\paperauthor\par}
  \vspace{.18em}
  {\small\textit{\paperaffiliation}\enspace\textperiodcentered\enspace
    \href{mailto:\paperemail}{\paperemail}\par}
  \vspace{.36em}
  {\small\paperdate\par}
\endgroup
\begin{quotation}\small
\noindent\textit{Preface on the use of AI.}\enspace This work was developed with extensive use of
OpenAI ChatGPT (Sol 5.6, Sol 6.2, Astra 6.2 and Astra 6.3). The models contributed to the
mathematical construction, the development and internal checking of the proofs, and the drafting,
translation and revision of the manuscript.
\par\medskip
\noindent\textbf{Abstract.}\enspace We construct a compactly generated, topologically simple,
totally disconnected locally compact group \(S\) admitting an abstract epimorphism onto
\((\FF,+)\) with dense kernel. The construction starts with a free pro-\(3\) group \(U\) of
countably infinite rank. Inside its commensurator we build a compactly generated group \(G\) in
which \(U\) is compact open and every proper closed normal subgroup \(K\) satisfies
\(K\cap U\le\Phi(U)\). An infinite family of local characters therefore survives passage to a
topologically simple quotient. We combine them into an abstract abelian quotient of cardinality
\(2^{\aleph_0}\). We also prove that \(S\) is not compactly presented.
\end{quotation}

\section{The problem and the construction}\label{sec:intro}

Caprace and Monod asked whether a compactly generated, topologically simple locally compact group
can have a proper dense normal subgroup \cite[Question~II.10]{CM}. This is Problem~19.73 in the
\emph{Kourovka Notebook} \cite{Kourovka}. Throughout, topological groups are Hausdorff. A
nontrivial group is \emph{topologically simple} if its only closed normal subgroups are trivial or
the whole group. Abstract simplicity imposes this restriction on all normal subgroups. The two
formulations of the problem agree because the closure of a normal subgroup is normal.
\begin{mainthm}
There exist a second-countable, nondiscrete, compactly generated, totally disconnected locally
compact group \(S\) and a surjective abstract homomorphism
\[
                          \chi:S\twoheadrightarrow(\FF,+)
\]
such that \(S\) is topologically simple and \(\ker\chi\) is dense in \(S\). In particular, \(S\)
is not abstractly simple.
\end{mainthm}

Compact generation means algebraic generation by a compact set. Its role is illustrated by the
locally finite example of Caprace, Reid and Willis \cite[Example~1.1]{CRW}, which has a proper
dense normal subgroup and lacks compact generation. Our construction uses a compact open subgroup
and finitely many additional generators. The main difficulty is to retain enough local characters
when passing to a topologically simple quotient.

The key step is to find an element \(X\) of the compact open subgroup \(U\) that survives in every
nontrivial Hausdorff quotient of the ambient group \(G\). We then realize substitutions that
multiply a single free generator by \(X\), fixing the others. These substitutions force
\(K\cap U\le\Phi(U)\) for every proper closed normal subgroup \(K\) of \(G\). This is why the
local characters survive.

\newpage
\subsection{Outline of the proof}

The construction uses two different types of character. The character \(\eta\) detects the element
\(X=x^3\) in a compact open subgroup. It ensures that the closure of the union of a chain of
proper closed normal subgroups is still proper. An infinite sequence \((\lambda_m)\) gives a map
into a product of finite groups. Its invariance under conjugation on suitable open subgroups is
what makes the global argument work.
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.15\linewidth}p{.63\linewidth}r@{}}
\toprule
\textbf{Notation}&\textbf{Role in the construction}&\textbf{Sections}\\
\midrule
\(J,F,N\)&The discrete free product and the two initial kernels.&\ref{sec:model}\\
\(U,\Theta\)&Closure of \(N\) and the continuous surjection from \(U\) onto \(\prod_{m\ge1}\FF\).&\ref{sec:model}--\ref{sec:cocycles}\\
\(x,X,R\)&A conjugacy relation and a group in which \(X=x^3\) survives every nontrivial Hausdorff quotient.&\ref{sec:germs}\\
\(\rho,E_m,G\)&A paired basis and conjugations in \(G\) changing a single basis element.&\ref{sec:basis}--\ref{sec:actions}\\
\(K,S,A\)&The inclusion \(K\cap U\le\Phi(U)\), a maximal \(K\), and the groups \(S=G/K\) and \(A=UK/K\).&\ref{sec:normal}--\ref{sec:quotient}\\
\(\theta,\Psi,\chi\)&From a map on \(A\) to abstract surjections onto \(P/D_\Gamma\) and onto \(\FF\).&\ref{sec:quotient}--\ref{sec:global}\\
\bottomrule
\end{tabular}
\end{center}

We write \(\ZZ_3\) for the additive group of \(3\)-adic integers. We take all topological
quotients by closed normal subgroups and endow them with the quotient topology. We compose maps
from right to left and write \([a,b]=aba^{-1}b^{-1}\). Unless a closure is indicated, angle
brackets denote algebraic generation.

\subsection{Two facts about free pro-3 bases}\label{ss:free}
A pro-\(3\) group is an inverse limit of finite \(3\)-groups with the profinite topology. For such
a group \(L\), set
\[
               \Phi(L)=\cl{\cyc{z^3,[z,w]\mid z,w\in L}} .
\]
The quotient \(L/\Phi(L)\) is a profinite vector space over \(\FF\). A family converges to zero if
every neighbourhood of zero contains all but finitely many of its members. A \emph{topological
basis} is a family \((v_i)_{i\in I}\) converging to zero for which \((t_i)\mapsto\sum_i t_i v_i\)
is a topological isomorphism from \(\prod_I\FF\) onto the space. The sum is defined in every
finite quotient, where only finitely many terms contribute. We use \emph{countably based} to mean
that there is a countable neighbourhood basis at the identity. In this case \(I\) is at most
countable.

A \emph{convergent free basis} of a free pro-\(3\) group is a topologically generating family
converging to \(1\) with the following universal property. Every assignment of its elements to a
family converging to \(1\) in a pro-\(3\) group extends uniquely to a continuous homomorphism.
Existence and uniqueness for any prescribed set of indices are standard \cite[Definition~2.2.2 and
Proposition~2.2.3]{Ribes}. In particular, reindexing does not affect convergence.

\begin{lem}\label{lem:lifts}
Let \(L\) be a countably based free pro-\(3\) group. A family converging to \(1\) in \(L\) whose
images form a topological basis of \(L/\Phi(L)\) is a convergent free basis of \(L\). Every finite
family independent modulo \(\Phi(L)\) extends to such a basis with the prescribed elements as
lifts.
\end{lem}
\begin{proof}
Every proper closed subgroup \(M\) of a pro-\(3\) group \(L\) lies in the inverse image of a
maximal subgroup of a finite quotient. Indeed, for some open normal subgroup \(O\) we have \(MO\ne
L\), and can work in \(L/O\). Every maximal subgroup of a finite \(3\)-group has index three and
contains all cubes and commutators. Hence any closed subgroup mapping onto the Frattini quotient
is the whole group.

We first spell out a lifting fact. If \(f:B\to A\) is a continuous epimorphism of countably based
profinite groups, then \(f\) is open, being a quotient map with \(f^{-1}(f(O))=O\ker f\) for each
open set \(O\). For \(a_n\to1\), take a descending neighbourhood basis \(B=B_0\ge B_1\ge\cdots\)
of open subgroups and lift \(a_n\) into \(B_{k(n)}\), where \(k(n)\) is the largest \(k\le n\)
with \(a_n\in f(B_k)\). Since every \(f(B_k)\) is a neighbourhood of \(1\), we have
\(k(n)\to\infty\). Finitely many prescribed lifts do not affect convergence.

Let \(L'\) be free pro-\(3\) on symbols indexed by the given family. It is countably based.
Indeed, a family in a finite group that converges to \(1\) has finite support. For each finite
target there are only countably many such assignments, and there are only countably many finite
groups up to isomorphism. The Frattini quotient of \(L'\) is the product of copies of \(\FF\) on
these indices. The maps in both directions are given by sending the symbols to the unit vectors
and summing the corresponding classes, respectively. Their composites fix topological generators.

The homomorphism \(\pi:L'\to L\) given by the family is therefore an isomorphism modulo Frattini.
Its image is compact, so the first paragraph implies that \(\pi\) is onto. Lift a convergent free
basis of \(L\) along \(\pi\) by the preceding lifting argument. The resulting section is
continuous and induces the inverse isomorphism modulo Frattini. Its image is closed and hence all
of \(L'\), by the same criterion. Thus \(\pi\) is an isomorphism.

Finally, a finite family of independent classes remains independent in a suitable finite quotient,
obtained by separating the finitely many nonzero linear combinations from zero. A linear
retraction there onto the projected span gives a continuous retraction onto the original span. In
the closed complement choose a descending countable basis of open subspaces with zero
intersection. Split each successive finite-dimensional quotient by choosing a finite-dimensional
complement inside the preceding subspace. The union of bases of these complements is a topological
basis, by successive expansion and completeness. Lift it as above, keeping the prescribed
elements, and apply the first assertion.
\end{proof}

\section{The discrete model and its pro-3 closure}\label{sec:model}

Let \(H=\Aalt\) act naturally on \(\{1,2,3,4,5\}\). With \(e_i\) the standard basis of \(\ZZ^5\), put
\[
  \Lambda=\{(n_1,\ldots,n_5)\in\ZZ^5\mid\textstyle\sum_i n_i=0\},
  \qquad V=\Lambda/3\Lambda,\qquad B=V^{(\Lambda)} .
\]
Identify \(V\) with the sum-zero hyperplane in \(\FF^5\) by reducing the basis \(e_i-e_5\),
\(1\le i\le4\). We use the restriction of the dot product
\(\langle v,w\rangle=\sum_{j=1}^5 v_jw_j\) in the five ambient coordinates. An element of \(B\) is
a finitely supported function on \(\Lambda\). Write \(\tau_\ell\) for translation by
\(\ell\in\Lambda\). The actions are given by
\[
  (\tau_\ell\xi)(y)=\xi(y-\ell),\qquad
  (g\xi)(y)=g\bigl(\xi(g^{-1}y)\bigr)\quad(g\in H).
\]
Define
\[
 \mD=B\rtimes(\Lambda\rtimes H),\qquad
 s=e_1-e_2,\qquad \tau=\tau_s,\qquad
 f(0)=s\bmod 3\Lambda,\quad f(y)=0\ (y\ne0).
\]
Let \(J=H_1*H_2*H_3\) be the abstract free product of three copies of \(H\). Map the three factors
to \(H,\tau H\tau^{-1},fHf^{-1}\) by the indicated conjugations. The resulting homomorphism is
denoted by \(\alpha:J\to\mD\). Its composite with \(\mD\to H\) is the folding map \(\nu:J\to H\),
which is the identity on each copy.

\begin{lem}\label{lem:discrete}
The map \(\alpha\) is surjective. The folding kernel \(F=\ker\nu\) is free of rank \(118\), and
\(N=\ker\alpha\) is contained in \(F\).
\end{lem}
\begin{proof}
For \(g=(1\,3)(4\,5)\) we have \(s-gs=e_1-e_3\). Thus \((\tau g\tau^{-1})g^{-1}\) is translation
by this root. Since \(H\) acts doubly transitively, conjugation gives all roots \(e_i-e_j\), which
generate \(\Lambda\). Similarly, \((fgf^{-1})g^{-1}\) is the function supported at \(0\) with
value \(e_1-e_3\bmod 3\Lambda\). Conjugating it and taking sums yields every value of \(V\) at
every lattice site. This generates \(B\) and hence \(\mD\).

The kernel \(F\) meets every conjugate of each of the three factors trivially. It therefore acts
freely on the Bass--Serre tree of the free product \cite{Trees}. A graph of groups for the product
is a path with three vertices and two trivial edge groups. The quotient graph for \(F\) has one
vertex for each factor, since \(\nu(H_i)=H\), and has \(2|H|=120\) edges. Its fundamental group
has rank \(120-3+1=118\). The inclusion of kernels follows from the factorization of \(\nu\).
\end{proof}

The section \(H_1\) of \(\nu\) acts by conjugation on \(F\), hence by continuous automorphisms on
the pro-\(3\) completion \(\Fhat\). This completion is free pro-\(3\) on the same finite basis, by
the universal property applied to all finite \(3\)-group quotients. Put
\[
           J=F\rtimes H\longrightarrow E=\Fhat\rtimes H,\qquad
           U=\cl{N}^{\,E}.
\]
The map has dense image by construction. We check injectivity on \(F\). In the algebra of
noncommutative formal power series over \(\FF\) let \(I\) be the augmentation ideal and send the
free generators \(z_i\) to \(1+Z_i\) in \(1+I\). Take a nonempty reduced word
\(z_{i_1}^{l_1}\cdots z_{i_t}^{l_t}\) in syllables, with \(l_j\ne0\) and \(i_j\ne i_{j+1}\). Put
\(d_j=3^{v_3(l_j)}\). In characteristic three,
\[
  (1+Z_{i_j})^{l_j}=(1+Z_{i_j}^{d_j})^{l_j/d_j}
       =1+(l_j/d_j)Z_{i_j}^{d_j}+\text{higher-degree terms}.
\]
This holds for negative exponents as well, by formal inversion. The monomial \(Z_{i_1}^{d_1}\cdots
Z_{i_t}^{d_t}\) has \(t\) blocks. To obtain it one must take a nonconstant term from every
syllable, and its coefficient is the nonzero product of the displayed coefficients. For \(D=\sum_j
d_j\) the word therefore survives in \(1+(I/I^{D+1})\), a finite \(3\)-group since the number of
variables is finite. We may regard \(J\) as a subgroup of \(E\).

Since \(N\le F\), we have \(U\le\Fhat\). The normalizer of the closed subgroup \(U\) is closed in
\(E\) and contains the dense subgroup \(J\), so \(U\lhd E\). The closed subgroup theorem for free
pro-\(p\) groups gives freeness of \(U\) \cite[Corollary~7.7.5]{RZ}. The group \(U\) is countably
based, as is the finitely generated pro-\(3\) group \(\Fhat\).

\section{Five characters at each level}\label{sec:cocycles}

We obtain the local characters from explicit finite extensions. For \(1\le i\le5\) put
\(d_i=(1,1,1,1,1)-5e_i\in\Lambda\), for \(m\ge1\) put \(\Lambda_m=\Lambda/3^{m+1}\Lambda\), and
write \(T=\FF^5\), with coordinate vectors \(\mathbf e_i\). Let \(B_m=V^{\Lambda_m}\) be the
additive group of functions on the finite lattice. The reduction map \(B\to B_m\) is given by
summation over fibres,
\[
                   \xi_m(\bar y)=\sum_{y\mapsto\bar y}\xi(y).
\]
For \(\xi,\zeta\in B_m\) define \(\mathfrak b_m(\xi,\zeta)\in T\) by
\begin{equation}\label{eq:cocycle}
  \mathfrak b_m(\xi,\zeta)_i=
  \sum_{y\in\Lambda_m}\langle \xi(y),\zeta(y+3^m d_i)\rangle .
\end{equation}
Summation over fibres intertwines the translation and permutation actions. Thus reduction on \(B\)
and \(\Lambda\) defines a homomorphism on \(\mD\). The form \(\mathfrak b_m\) is bilinear and
translation invariant. It is \(H\)-equivariant since \(g d_i=d_{g(i)}\) and coordinate
permutations preserve the dot product.

\newpage
\begin{prop}\label{prop:detectors}
There exist continuous homomorphisms \(\psi_m:U\to T\) and elements \(c_{n,i}\in N\), for
\(m,n\ge1\) and \(1\le i\le5\), satisfying
\begin{equation}\label{eq:markers}
     \psi_m(c_{n,i})=
     \begin{cases}\mathbf e_i& m=n,\\0&m\ne n,\end{cases}
     \qquad c_{n,i}\longrightarrow 1\quad(n\to\infty).
\end{equation}
For \(z\in J\) and \(u\in U\) we have \(\psi_m(zuz^{-1})=\nu(z)\psi_m(u)\).
The homomorphism \(\psi=(\psi_m)_m:U\to\prod_{m\ge1}T\) is surjective.
\end{prop}
\begin{proof}
On \(B_m\times T\) define multiplication by
\[
    (\xi,t)(\zeta,t')=(\xi+\zeta,t+t'+\mathfrak b_m(\xi,\zeta)).
\]
Bilinearity gives the cocycle identity and hence associativity. The result is a finite \(3\)-group
\(\widetilde B_m\) extending \(B_m\) by the central subgroup \(T\). The invariance properties of
\eqref{eq:cocycle} give the semidirect product
\[
 \widetilde{\mD}_m=\widetilde B_m\rtimes(\Lambda_m\rtimes H)
 \longrightarrow \mD_m=B_m\rtimes(\Lambda_m\rtimes H).
\]
Translations act trivially on \(T\), and \(H\) acts by permuting its five coordinates. In
particular, \(T\) is central in the subgroup with trivial \(H\)-component.

We lift the map \(J\to\mD_m\) induced by \(\alpha\). For \(H_1\) choose the standard copy of
\(H\). For \(H_2,H_3\) take its conjugates by the lifts of \(\tau,f\) with zero central
coordinate. The universal property of the free product yields a homomorphism
\(J\to\widetilde{\mD}_m\). Its restriction to \(F\) lands in the finite \(3\)-group \(\widetilde
B_m\rtimes\Lambda_m\) and thus extends continuously to \(\Fhat\). Equivariance under \(H_1\)
extends by density and gives a homomorphism \(E\to\widetilde{\mD}_m\). Elements of \(N\) map into
\(T\) because they are already trivial in \(\mD\). The same holds for the closure \(U\).
Restriction to \(U\) gives \(\psi_m\) with the stated equivariance.

By Lemma~\ref{lem:discrete} choose \(a,t_i\in F\) mapping in \(\mD\) to \(f\) and translation by
\(d_i\), respectively. Set
\[
            c_{n,i}=[a,t_i^{\,3^n}a t_i^{-3^n}]^2 .
\]
The images of the two entries of this commutator in \(\mD\) are functions in the abelian subgroup
\(B\). Hence \(c_{n,i}\in N\). In \(B_m\) the two functions \(\xi,\zeta\) are supported at \(0\)
and \(3^n d_i\), respectively, with common value \(\bar s=s\bmod3\Lambda\). Their lifts have
trivial components in \(\Lambda_m\) and \(H\). The two products in opposite orders differ by a
central element, so the commutator of the lifts is
\[
        (0,\mathfrak b_m(\xi,\zeta)-\mathfrak b_m(\zeta,\xi)).
\]
In particular this expression is independent of the chosen central coordinates.
A displacement contributes only if
\[
                  3^n d_i\equiv\ \pm 3^m d_j
                    \pmod {3^{m+1}\Lambda}.
\]
If \(n>m\), the first term vanishes on the lattice at level \(m\), whereas the second is nonzero.
If \(n<m\), division by \(3^n\) followed by reduction modulo three would give \(d_i\equiv0\). For
\(n=m\), the five vectors \(d_i\bmod3\Lambda\) are distinct. Each has one coordinate equal to
\(2\) and four equal to \(1\). None is the negative of another. Thus the only contribution has
positive sign and occurs for \(i=j\), with value \(\langle\bar s,\bar s\rangle=2\). Squaring gives
\(4=1\) in \(\FF\). In every finite continuous quotient of \(\Fhat\), the power \(t_i^{3^n}\) is
eventually trivial, proving convergence in \eqref{eq:markers}. Finally \(\psi(U)\) is compact and
contains all finitely supported sequences, which are dense in the product. This proves
surjectivity.
\end{proof}

Write \(\lambda_m=\sum_{i=1}^5(\psi_m)_i\) and \(\mu_m=(\psi_m)_1\). The map
\begin{equation}\label{eq:theta}
        \Theta=(\lambda_m)_{m\ge1}:U\twoheadrightarrow
        P=\prod_{m\ge1}(\FF,+)
\end{equation}
is continuous and \(J\)-invariant. It is onto since \(\psi\) is onto and summation \(T\to\FF\) is
surjective. Every finite subset of \(P\) generates a finite subgroup, so \(U\) cannot be
topologically finitely generated. It consequently has a countably infinite convergent free basis.

\section{Conjugacy to the third power}\label{sec:germs}

Write \(\mH=\Comm(U)_{\mathrm s}\) for the abstract commensurator of \(U\) with the strong
topology \cite[\S3]{BEW}. Its elements are germs of continuous isomorphisms between open subgroups
of \(U\). Two representatives are equivalent if they coincide on some open subgroup of their
common domain. Multiplication is composition after restriction. For \(u\in U\) let \(c_u\) be the
germ of conjugation by \(u\). The images of open subgroups under \(u\mapsto c_u\) form a
neighbourhood basis at \(1\) in \(\mH\). If \(\alpha:V\to W\) represents a germ \([\alpha]\), then
\[
             [\alpha]\,c_u\,[\alpha]^{-1}=c_{\alpha(u)}
                         \qquad(u\in V).
\]
Indeed the two sides already agree on \(W\). This formula will identify the action of a
representative with conjugation in the ambient group.

\begin{lem}\label{lem:germs}
The inner conjugation map identifies \(U\) with a compact open subgroup of \(\mH\). Here
\(\Aut(U)\) denotes the group of continuous automorphisms. The map \(\Aut(U)\to\mH\) is injective.
Conjugation on \(U\) gives a homomorphism \(\iota:E\to\mH\) whose restriction to \(U\) is the
preceding identification.
\end{lem}
\begin{proof}
A nontrivial abelian free pro-\(3\) group has just one free generator. Two generators would allow
a surjection onto the nonabelian upper unitriangular group \(\mathrm{UT}_3(\FF)\), by sending them
to \(I+E_{12}\) and \(I+E_{23}\) and all other generators to \(1\). A free pro-\(3\) group of rank
one is isomorphic to \(\ZZ_3\). The closed subgroup theorem now excludes nontrivial finite cyclic
subgroups, so \(U\) is torsion-free.

The kernel of \(u\mapsto c_u\) is the virtual centre of \(U\), consisting of the elements
centralizing an open subgroup. Take distinct free generators \(p_1,p_2\). If \(z\) lies in the
virtual centre, it centralizes a nontrivial power \(p_i^{3^{n_i}}\) of each, since every open
subgroup contains an open normal subgroup of \(3\)-power index. Each group
\(L_i=\cl{\cyc{z,p_i^{3^{n_i}}}}\) is abelian and free pro-\(3\), hence isomorphic to \(\ZZ_3\).
Take the continuous homomorphism \(U\to\ZZ_3\) sending \(p_1\) to \(1\) and all other free
generators to \(0\). Its restriction to \(L_1\) is injective, since its image is infinite and
every nonzero closed subgroup of \(\ZZ_3\) has finite index. Its restriction to \(L_2\) kills the
open subgroup generated topologically by \(p_2^{3^{n_2}}\) and hence is zero, since \(\ZZ_3\) is
torsion-free. As \(z\) belongs to both groups, \(z=1\). The definition of the strong topology
identifies \(U\) with a compact open subgroup, and \(\mH\) is Hausdorff by
\cite[Proposition~3.2(b)]{BEW}.

If an automorphism \(\alpha\) is the identity on an open subgroup, it is the identity on an open
normal subgroup \(O\) of \(U\) contained therein. For \(u\in U\) and \(v\in O\), comparing
\(\alpha(uvu^{-1})\) with \(uvu^{-1}\) shows that \(\alpha(u)^{-1}u\) centralizes \(O\). The
preceding argument gives \(\alpha(u)=u\). Finally \(U\lhd E\), and conjugation by every element of
\(E\) is continuous on \(U\). This defines \(\iota\). We use \(\iota\) as an abstract homomorphism
on \(E\). The density argument requires continuity only on \(U\), as just proved.
\end{proof}

In the first factor \(H_1\) put \(h=(3\,4\,5)\), \(\kappa=(1\,3)(2\,4)\) and \(\rho=\iota(\kappa)\). Write
\begin{equation}\label{eq:anchor}
 A_0=U\rtimes\cyc h,\qquad u=c_{1,5}c_{1,1}^{-1},\qquad
 x=uh,\qquad X=x^3,\qquad Y=\rho(X).
\end{equation}
The action of \(h\) on the quotient \(T\) given by \(\psi_1\) has order three. Inner automorphisms
of \(U\) act trivially on every abelian quotient. Thus neither \(h\) nor \(h^2\) acts by an inner
automorphism. By Lemma~\ref{lem:germs}, an element \(zh^i\) of \(A_0\) in \(\ker\iota\) must have
\(h^i=1\), and then \(z=1\). Moreover \(U\) is open in \(A_0\) and in its image and the topologies
on \(U\) agree. The restriction \(\iota|_{A_0}\) is therefore a topological embedding. We identify
the compact open pro-\(3\) group \(A_0\) with its image. We retain \(\iota(J)\) for the image of
\(J\).

All the \(\lambda_m\), as well as the \(\mu_m\), are \(h\)-invariant, since \(h\) fixes the first
coordinate of \(T\) and permutes the remaining coordinates. They extend to \(A_0\) by taking value
zero on \(h\). In particular \(\lambda_m(x)=0\) for every \(m\). From
\(x^3=u(huh^{-1})(h^2uh^{-2})\) we obtain \(X\in N\) and
\begin{equation}\label{eq:XY}
    \psi_1(X)=\mathbf e_3+\mathbf e_4+\mathbf e_5,\qquad
    \psi_1(Y)=\mathbf e_1+\mathbf e_2+\mathbf e_5 .
\end{equation}
Indeed, \(\psi_1(u)=\mathbf e_5-\mathbf e_1\), and cubing applies the sum \(1+h+h^2\) to this
vector. For \(m>1\) both images are zero. The classes of \(X,Y\) in \(U/\Phi(U)\) are independent,
as can already be seen in \eqref{eq:XY}.

\begin{prop}\label{prop:chart}
There exist an open subgroup \(C\le A_0\), an element \(b\in U\) and a continuous involution
\(\sigma\in\Aut(C)\) with \(x,bXb^{-1}\in C\) and \(\sigma(x)=bXb^{-1}\). The involution
represents a germ, also denoted by \(\sigma\), that preserves every \(\lambda_m\) on one common
open subgroup of \(U\). In \(\mH\) we have
\begin{equation}\label{eq:power3}
                     t=b^{-1}\sigma,\qquad txt^{-1}=x^3 .
\end{equation}
\end{prop}
\begin{proof}
\emph{An open free pro-\(3\) subgroup containing \(x\).}
By \(h\)-equivariance and surjectivity of \(\psi_1\), we have a continuous epimorphism
\[
        q:A_0\longrightarrow T\rtimes\cyc h,\qquad
        q(zh^i)=(\psi_1(z),h^i).
\]
In this semidirect product \(h=(3\,4\,5)\) permutes the coordinates of \(T\). By \eqref{eq:XY},
\(q(x)^3=(\psi_1(X),1)\) has order three. Hence \(q(x)\) has order nine. The target has order
\(3^6=729\). Set
\[
                         T_0=q^{-1}\bigl(\cyc{q(x)}\bigr).
\]
We have \([A_0:T_0]=81\). An element of order three in \(T_0\) would project nontrivially to
\(\cyc h\), since \(U\) is torsion-free. Yet its image under \(q\) would lie in the unique
subgroup of order three of \(\cyc{q(x)}\), namely \(\cyc{q(x)^3}\), which projects trivially to
\(\cyc h\). The projection factors through \(q\), giving a contradiction. Hence \(T_0\) has no
element of order three. Its open subgroup \(T_0\cap U\) is free pro-\(3\), being closed in \(U\).
Serre's theorem \cite[Corollary~2]{SerreCD} now shows that \(T_0\) is free pro-\(3\). Here the
theorem applies to a pro-\(3\) group with a free open subgroup, with no restriction on the rank.

Put \(b=c_{2,1}c_{2,2}^{-1}\in T_0\), where membership follows from \(q(b)=1\). Identify \(h\)
with \(1\in\FF\) under the projection \(A_0\to\cyc h\). The pair consisting of this projection and
\(\mu_2\) takes the values \((1,0)\) and \((0,1)\) on the two elements \(x,b\), respectively. By
Lemma~\ref{lem:lifts} we may include \(x,b\) in a convergent free basis of \(T_0\).

\pstep{Separating two elements in an index-nine subgroup.}
We need \(x\) and a conjugate of its cube to belong to one free basis of a smaller group. Put
\(D=\ZZ/9\ZZ\), let \(\mathbf u_0,\mathbf u_1,\mathbf u_2\) be the coordinate vectors in \(D^3\),
and let \(c\) have order three and send \(\mathbf u_i\) to \(\mathbf u_{i+1}\) with indices modulo
three. Form
\[
   L=D^3\rtimes\cyc c,\qquad B_* = D\times 3D\times D\le D^3.
\]
The rule \(x\mapsto(\mathbf u_0,1)\), \(b\mapsto(0,c)\), with all the other free generators sent
to \(1\), defines a continuous epimorphism \(\xi:T_0\to L\). Indeed, \(L\) has order
\(9^3\cdot3=2187\) and the conjugates of \((\mathbf u_0,1)\) generate the base. Put
\[
         C=\xi^{-1}(B_*),\qquad y=bx^3b^{-1}.
\]
Then \([T_0:C]=3\cdot3=9\), \(x,y\in C\), and \(\xi(y)=(3\mathbf u_1,1)\). On the additive group
\(B_*\) the homomorphism
\[
        (v_0,v_1,v_2)\longmapsto
          (v_0\bmod3,\ v_1/3\bmod3)\ \in\FF^2
\]
is well defined since multiplication by three identifies \(\ZZ/3\ZZ\) with \(3D\). Its composite
with \(\xi|_C\) sends \(x\) to \((1,0)\) and \(y\) to \((0,1)\). Thus \(x,y\) are independent
modulo \(\Phi(C)\). As \(C\) is a closed subgroup of the free pro-\(3\) group \(T_0\), it too is
free pro-\(3\). All the groups \(A_0,T_0,C\) are countably based, since \(U\) is countably based
and open of finite index in \(A_0\). Lemma~\ref{lem:lifts} gives a common convergent free basis of
\(C\) containing \(x,y\).

There is also a geometric description of this calculation. A right coset \(B_*(v,c^i)\)
corresponds to \((i,j)\in\FF^2\) with \(j=v_1\bmod3\). Right multiplication by the images of \(b\)
and \(x\) gives
\begin{equation}\label{eq:schreier}
               (i,j)b=(i+1,j),\qquad
               (i,j)x=(i,j+\boldsymbol{1}_{i=1}).
\end{equation}
In Figure~\ref{fig:schreier} the loop at the base vertex reads \(x\). The tree path \(bx^2\), the
closing \(x\)-edge and the return along \(b^{-1}\) read \(y\). Thus the two elements singled out
by the finite quotient are also the two Schreier generators associated with the dashed edges
\cite[Theorem~2.6.1]{Ribes}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.3cm,y=1.13cm,>=Stealth,
 pt/.style={circle,draw=ink!57,fill=white,inner sep=2.5pt,font=\small},
 tr/.style={->,draw=accent,semithick,shorten >=1pt,shorten <=1pt},
 ot/.style={->,draw=second,densely dashed,semithick,shorten >=1pt,shorten <=1pt}]
 \foreach \i in {0,1,2}{\foreach \j in {0,1,2}{
   \node[pt] (p\i\j) at (\i,-\j) {\(\i,\j\)};}}
 \foreach \j in {0,1,2}{
   \draw[tr] (p0\j)--node[above,font=\footnotesize]{\(b\)} (p1\j);
   \draw[tr] (p1\j)--node[above,font=\footnotesize]{\(b\)} (p2\j);}
 \draw[tr] (p10)--node[right,font=\footnotesize]{\(x\)} (p11);
 \draw[tr] (p11)--node[right,font=\footnotesize]{\(x\)} (p12);
 \draw[ot] (p00) to[out=145,in=215,looseness=6] node[left,font=\footnotesize]{\(x\)} (p00);
 \draw[ot,rounded corners=5pt] (p12.south) -- ++(0,-.42)
     -| (2.55,-1) node[right,font=\footnotesize]{\(x\)}
     |- (1,.43) -- (p10.north);
\end{tikzpicture}
\caption{The nine right cosets of \(C\) in \(T_0\). Solid edges form a spanning tree rooted at
\((0,0)\). The dashed edges give \(x\) and \(bx^3b^{-1}\). Other edges are
omitted.}\label{fig:schreier}
\end{figure}

\pstep{Passage to the commensurator.}
Interchanging \(x,y\) in the chosen basis and fixing all its other members defines a continuous
involution \(\sigma\) of \(C\). For every \(m\), the extension of \(\lambda_m\) to \(A_0\)
vanishes on \(x\) and on \(y=bx^3b^{-1}\). Thus \(\lambda_m\circ\sigma=\lambda_m\) on \(C\), by
equality on topological generators.

The subgroup \(C\) is commensurable with \(U\). More precisely,
\[
                    W=(C\cap U)\cap \sigma(C\cap U)
\]
is open in \(U\), normal in \(C\) and stable under \(\sigma\). Indeed \(C\cap U\) is open and
normal in \(C\), as is its image under \(\sigma\), and \(\sigma^2=1\). The restriction
\(\sigma|_W\) represents the required germ and preserves all coordinates of \(\Theta\) on \(W\).
The element \(x\) normalizes \(W\) since \(x\in C\) and \(W\lhd C\). For \(w\in W\) we have the
identity of representatives
\[
       \sigma\bigl(x\sigma^{-1}(w)x^{-1}\bigr)=ywy^{-1}.
\]
Thus \(\sigma x\sigma^{-1}=y\) as germs. Conjugating this equality by \(b^{-1}\) gives \eqref{eq:power3}.
\end{proof}

\subsection{A subgroup without nontrivial discrete quotients}\label{ss:residual}
Put
\[
            G_0=\cyc{U,\iota(J),\sigma}\le\mH,\qquad
            R=\fncl{U}{G_0}.
\]
Here \(\fncl{U}{G_0}\) denotes the abstract normal closure, the subgroup generated algebraically
by the conjugates of \(U\). It is open and closed since it contains \(U\). The group \(G_0\) is
open and compactly generated because \(J\) is finitely generated.

\begin{lem}\label{lem:killx}
Let \(\varphi\) be a continuous homomorphism into a Hausdorff group, defined on a subgroup of
\(\mH\) containing \(U\) and \(\iota(J)\). If \(\varphi(x)=1\), then
\(\varphi(\iota(J))=\varphi(U)=1\).
\end{lem}
\begin{proof}
Write \(h_i\) for the copy of \(h\) in \(H_i\). From \(x=uh\) we get
\(\varphi(\iota(h_1))\in\varphi(U)\). Since \(h\) fixes \(s\) and \(0\), it commutes with \(\tau\)
and \(f\) in \(\mD\). Thus \(\alpha(h_i)=\alpha(h_1)\), whence \(h_i h_1^{-1}\in N\) for all
\(i\). As \(\iota(N)\subset U\), all three images lie in \(\varphi(U)\).

The group \(\varphi(\iota(J))\) normalizes \(\varphi(U)\). Each \(h_i\) normally generates the
corresponding simple factor \(H_i\), so the entire image of each \(H_i\) is contained in
\(\varphi(U)\). The latter is pro-\(3\), being a Hausdorff quotient of the compact pro-\(3\) group
\(U\). Every finite subgroup of a pro-\(3\) group is a \(3\)-group, whereas a nontrivial image of
\(H_i\) would have order \(60\). Thus \(\varphi\) kills \(\iota(J)\). Its closed kernel contains
\(\iota(N)\), dense in \(U\), proving the claim.
\end{proof}

\begin{prop}\label{prop:protect}
The group \(R\) contains \(\iota(J)\), has index at most two in \(G_0\), is compactly generated
and has no nontrivial continuous discrete quotient. Let \(f_1,\ldots,f_d\in\Aut(U)\) and put
\[
                   G'=\cyc{R,f_iRf_i^{-1}\ (1\le i\le d)} .
\]
Then \(G'\) is open and compactly generated, has no nontrivial continuous discrete quotient, and
satisfies \(X\notin K\) for every proper closed normal subgroup \(K\) of \(G'\).
\end{prop}
\begin{proof}
Let \(G_0\) map continuously to a discrete group. The image of \(A_0\) is a finite \(3\)-group.
The image of \(x\) is conjugate to its cube by \eqref{eq:power3}, and hence trivial, since cubing
strictly reduces every nontrivial \(3\)-power order. By Lemma~\ref{lem:killx} the map kills
\(\iota(J)\) and \(U\), hence \(R\). Apply this to \(G_0/R\), which is discrete. We get
\(\iota(J)\le R\) and \(G_0/R\) is generated by the image of the involution \(\sigma\), so
\([G_0:R]\le2\).

For compact generation take a symmetric compact generating set \(B_0\) of \(G_0\) and a finite
right transversal \(T'\) of \(R\) containing \(1\). Schreier rewriting shows that \(R\) is
generated by the compact set \(R\cap T'B_0(T')^{-1}\). If \(O\lhd R\) were open and proper, its
conjugacy orbit under \(G_0\) would have at most \([G_0:R]\) elements. Thus its core
\(\bigcap_{g\in G_0}gOg^{-1}\) would be open and normal in \(G_0\), and would have to contain
\(R\) by the first paragraph. This contradicts \(O<R\).

Each conjugate \(f_iRf_i^{-1}\) contains \(U\) because \(f_i\) normalizes \(U\). The group \(G'\)
is open and generated by a finite union of compact generating sets. A continuous homomorphism to a
discrete group kills \(R\) and each conjugate, hence \(G'\).

Finally \(x\in A_0\le R\), and \(t=b^{-1}\sigma\) has square in \(R\) since \(b\in U\) and
\([G_0:R]\le2\). Applying \eqref{eq:power3} twice gives a relation internal to \(R\),
\begin{equation}\label{eq:ninth}
                       t^2xt^{-2}=x^9.
\end{equation}
If \(K\lhd G'\) is closed and \(X=x^3\in K\), then \(x^9\in K\) and \eqref{eq:ninth} implies
\(x\in K\). Lemma~\ref{lem:killx}, applied to the quotient map on \(R\), yields \(U\le K\). Thus
\(G'/K\) is discrete, and the preceding paragraph forces \(K=G'\).
\end{proof}

\section{A free basis adapted to the involution}\label{sec:basis}

The involution \(\rho\) induced by \((1\,3)(2\,4)\) belongs to \(R\) by
Proposition~\ref{prop:protect}. We need \(\rho\) to interchange the elements of a basis in pairs,
with \(X,Y\) as one prescribed pair. Let \(\delta_m\) denote the unit vector at index \(m\) in
\(P\). For a free basis element \(g\), write \(\eps_g:U\to\FF\) for the continuous homomorphism
taking value \(1\) at \(g\) and zero at all other basis elements.

\begin{prop}\label{prop:basis}
The group \(U\) has a convergent free basis consisting of the pairs
\begin{equation}\label{eq:basis}
   (w_n,w'_n)_{n\in\ZZ},\qquad (a_m,b_m)_{m\ge1},\qquad w_0=X,\quad w'_0=Y.
\end{equation}
The involution \(\rho\) interchanges the members of every pair. Moreover,
\[
  \Theta(w_n)=\Theta(w'_n)=0,\qquad
  \Theta(a_m)=\Theta(b_m)=\delta_m,\qquad
  \lambda_m=\eps_{a_m}+\eps_{b_m}.
\]
\end{prop}
\begin{proof}
Set \(\mathcal V=U/\Phi(U)\) and denote classes in this space by bars. Every continuous
\(\FF\)-valued character factors through it. Since \(2\) is invertible in \(\FF\), the continuous
projections \(P_\pm=(1\pm\rho)/2\) give
\[
      \mathcal V=\mathcal V^+\times\mathcal V^-,\qquad
      \mathcal V^\pm=P_\pm\mathcal V .
\]
The \(\rho\)-invariance of \(\Theta\) implies that it vanishes on \(\mathcal V^-\) and maps the
positive eigenspace onto \(P\). Put \(K^+=\ker(\Theta|_{\mathcal V^+})\), \(p_*=P_+\bar X\) and
\(q_*=P_-\bar X\). Both \(p_*\) and \(q_*\) are nonzero by the independence of
\(\psi_1(X),\psi_1(Y)\) in \eqref{eq:XY}. Also, \(p_*\in K^+\) since \(\Theta(X)=0\).

The spaces \(K^+\) and \(\mathcal V^-\) both have countably infinite topological bases. To see the
lower bound, use the maps induced by \(\psi_m\) on \(\mathcal V\). The following two vectors have
the indicated images at level \(m\) and zero image at every other level,
\[
 \begin{aligned}
 P_+(\bar c_{m,1}-\bar c_{m,2}) &\longmapsto
     (\mathbf e_1+\mathbf e_3-\mathbf e_2-\mathbf e_4)/2,\\
 P_-\bar c_{m,1} &\longmapsto (\mathbf e_1-\mathbf e_3)/2.
 \end{aligned}
\]
The first vector belongs to \(K^+\) and the second to \(\mathcal V^-\). These families are
linearly independent by \eqref{eq:markers}. Countable neighbourhood bases give the upper bound by
the construction in Lemma~\ref{lem:lifts}. The vectors \(s_m=P_+\bar c_{m,5}\) converge to zero
and satisfy \(\Theta(s_m)=\delta_m\). The map
\[
          (t_m)_{m\ge1}\longmapsto\sum_{m\ge1}t_m s_m
\]
is a continuous linear section of the restriction of \(\Theta\) to \(\mathcal V^+\). In each
finite quotient of the positive eigenspace only finitely many indices contribute, independently of
the coefficients. Thus the positive eigenspace is the topological direct product of \(K^+\) and
the image of the section.

Choose a topological basis of \(K^+\) indexed by \(\ZZ\) with \(p_*\) at index \(0\). Split off
the line spanned by \(p_*\) using a continuous functional nonzero on it, and choose a convergent
basis of the complement as in Lemma~\ref{lem:lifts}. Appending the \(s_m\) gives a positive basis
\((p_i)\) indexed by the disjoint union of \(\ZZ\) and a copy of \(\NN_{\ge1}\). Choose a negative
basis \((q_i)\) on the same index set, with \(q_*\) at index \(0\) in the first part. At the
prescribed index, \(p_*+q_*=\bar X\) and \(p_*-q_*=\bar Y\). For each \(i\) take \(p_i+q_i\) and
\(p_i-q_i\). These vectors are interchanged by \(\rho\) and give a topological basis of
\(\mathcal V\), since taking their half-sum and half-difference inverts the change of basis.

By the lifting argument in Lemma~\ref{lem:lifts}, choose lifts of the \(p_i+q_i\) converging to
\(1\), with \(X\) at the prescribed position. Apply \(\rho\) to them to obtain convergent lifts of
the \(p_i-q_i\), with \(Y\) paired with \(X\). Lemma~\ref{lem:lifts} gives a free basis of \(U\).
Label its pairs by \((w_n,w'_n)\) on the first index set and by \((a_m,b_m)\) on the second. The
asserted values of \(\Theta\) follow from the positive components of their classes. The equality
for \(\lambda_m\) holds on this basis and hence throughout \(U\).
\end{proof}

\section{Single-generator substitutions inside the group}\label{sec:actions}

Write \(u_0=w_0\) and \(u_m=a_m\) for \(m\ge1\). Define three automorphisms of \(U\) by listing,
for each of them, all the members of \eqref{eq:basis} that it changes.
\begin{equation}\label{eq:three}
 \begin{aligned}
 F_r(w_n)&=w_{n+1} &&(n\in\ZZ),\\
 F_j(w_1)&=w_0w_1,\\
 F_v(u_m)&=w_{m+3}u_m &&(m\ge0).
 \end{aligned}
\end{equation}
Each substitution extends to a continuous homomorphism. The shift permutes a convergent family,
and the multipliers \(w_{m+3}\) converge to \(1\). The inverse substitutions are given by
reversing the shift or inverting the multipliers, which are fixed by the respective substitutions.
All three automorphisms preserve \(\Theta\) on \(U\) by Proposition~\ref{prop:basis}. In the
commensurator put
\begin{equation}\label{eq:G}
        G=\cyc{R,F_rRF_r^{-1},F_jRF_j^{-1},F_vRF_v^{-1}}.
\end{equation}
Proposition~\ref{prop:protect} applies to \(G\). In particular, \(U\) is compact open and \(X\)
survives in the quotient by every proper closed normal subgroup.

Each of the three automorphisms is used as a conjugator in \eqref{eq:G}. The elements we need
\emph{in} \(G\) are
\[
  \beta(F)=F\rho F^{-1}\rho,\qquad
  r=\beta(F_r),\quad j=\beta(F_j),\quad v=\beta(F_v).
\]
Indeed \(F\rho F^{-1}\in FRF^{-1}\) and \(\rho\in R\). For an element \(e\) normalizing \(U\)
write \(e(z)=eze^{-1}\) on \(U\). Each \(F\) acts only on the first members \(w_n,a_m\) of the
pairs, while \(\rho F^{-1}\rho\) acts only on the second members \(w'_n,b_m\). Their product
therefore acts by \(F\) on the first members and by the transported inverse on the second. In
particular \(r(w_n)=w_{n+1}\), \(r(w'_n)=w'_{n-1}\), and \(r\) fixes all \(a_m,b_m\).

\begin{lem}\label{lem:elementary}
For every \(m\ge0\) there is an element \(E_m\in G\) normalizing \(U\) that fixes every member of
\eqref{eq:basis} except one. Its action on that element is
\begin{equation}\label{eq:elementary}
         E_0(w_{-2})=Xw_{-2},\qquad E_m(a_m)=Xa_m\quad(m\ge1).
\end{equation}
\end{lem}
\begin{proof}
For \(k=m+2\) put \(j_k=r^kjr^{-k}\). Its only nonidentity substitutions are
\[
 \begin{aligned}
    w_{m+3}&\longmapsto w_{m+2}w_{m+3},\\
    w'_{-m-1}&\longmapsto (w'_{-m-2})^{-1}w'_{-m-1}.
 \end{aligned}
\]
Put \(D_m=v^{-1}j_kvj_k^{-1}\). On \(u_m\) the four factors, applied from right to left, give
\[
 u_m\ \longmapsto\ u_m\ \longmapsto\ w_{m+3}u_m\
 \longmapsto\ w_{m+2}w_{m+3}u_m\
 \longmapsto\ w_{m+2}u_m .
\]
Here \(v\) fixes \(w_{m+2},w_{m+3}\). We check the other generators separately.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(i\ne m\), then \(j_k\) fixes both \(u_i\) and \(w_{i+3}\), so \(D_m(u_i)=u_i\). This
includes \(u_0=w_0\) when \(m>0\).
\item On the subgroup generated by \(w_n\) for \(n\ne0\), the map \(v\) is the identity and
\(j_k\) and its inverse preserve the subgroup, since \(m+2\ge2\).
\item On the second members of the pairs, \(j_k\) and its inverse use only
\(w'_{-m-1},w'_{-m-2}\). The map \(v\) changes only \(w'_0\) and the \(b_i\) there, using
multipliers of positive index at least three. The two maps commute on this half of the basis.
\end{enumerate}
Thus the sole nonidentity substitution is \(D_m(u_m)=w_{m+2}u_m\).

When \(m=0\) this gives \(D_0(w_0)=w_2w_0\). Set \(E_m=r^{-k}D_mr^k\). The multiplier becomes
\(r^{-k}(w_{m+2})=w_0=X\). For \(m>0\) the target stays \(a_m\). For \(m=0\) the target \(w_0\)
becomes \(w_{-2}\). This proves \eqref{eq:elementary} using elements of \(G\).
\end{proof}

\begin{lem}\label{lem:charts}
For every \(g\in G\) there is an open subgroup \(V_g\le U\) such that \(gV_gg^{-1}\) is open in \(U\) and
\[
                  \Theta(gzg^{-1})=\Theta(z)\quad(z\in V_g).
\]
A single open subgroup works for all coordinates of the map to \(P\).
\end{lem}
\begin{proof}
These commensurator elements form a subgroup. For \(g^{-1}\) use the image of the original domain.
For a product \(g_1g_2\) take the open subgroup
\[
   V=V_{g_2}\cap g_2^{-1}V_{g_1}g_2.
\]
It is open in \(U\) because conjugation by \(g_2\) maps \(V_{g_2}\) homeomorphically to an open
subgroup of \(U\). Its image under the product is open in \(U\), and the two identities for
\(\Theta\) apply successively on \(V\). This subgroup of the commensurator contains \(U\) since
\(P\) is abelian, \(\iota(J)\) by \eqref{eq:theta}, and \(\sigma\) by
Proposition~\ref{prop:chart}. Thus it contains \(G_0\), hence \(R\). It contains \(F_r,F_j,F_v\)
by \eqref{eq:three}, so it contains \(G\). A word in these elements requires only finitely many
restrictions of domains, each valid for the entire product \(P\).
\end{proof}

\section{Preserving the Frattini quotient}\label{sec:normal}

We now convert the exclusion of \(X\) from a proper closed normal subgroup into a constraint on
all the coordinates of its intersection with \(U\).

\begin{lem}[Detection in a finite quotient]\label{lem:separation}
Let \(L\) be a closed normal subgroup of a pro-\(3\) group \(U\), and let \(X\in U\smallsetminus
L\). There is a continuous epimorphism \(\pi_*:U\to Q\) onto a finite \(3\)-group such that
\(L\le\ker \pi_*\) and \(\pi_*(X)\) is central of order three.
\end{lem}
\begin{proof}
Finite continuous quotients separate points of \(U/L\). Choose one of least order in which the
image \(\zeta\) of \(XL\) is nontrivial, and denote it by \(Q\). The centre of the nontrivial
finite \(3\)-group \(Q\) contains a subgroup \(Z\) of order three. If \(\zeta\notin Z\), the
strictly smaller quotient \(Q/Z\) would still detect \(XL\). Thus \(1\ne\zeta\in Z\). Take the
composite \(U\to U/L\to Q\).
\end{proof}

The lemma applies even if \(XL\in\Phi(U/L)\). In that situation no character of \(U/L\) with
values in \(\FF\) detects \(XL\). The finite group \(Q\) need not be abelian.
\begin{teo}\label{thm:frattini}
For every proper closed normal subgroup \(K\) of the group \(G\) defined in \eqref{eq:G}, one has
\begin{equation}\label{eq:frattini}
                        K\cap U\ \le\ \Phi(U).
\end{equation}
\end{teo}
\begin{proof}
Set \(L=K\cap U\). This is a closed normal subgroup of \(U\), invariant under every element of
\(G\) normalizing \(U\). Proposition~\ref{prop:protect} gives \(X\notin L\). Choose
\(\pi_*:U\to Q\) as in Lemma~\ref{lem:separation} and put \(\zeta=\pi_*(X)\).

For \(m\ge0\), let \(g\) be the unique basis element changed by \(E_m\) in \eqref{eq:elementary}.
We claim that
\begin{equation}\label{eq:read}
        \pi_*(E_m z E_m^{-1})=\zeta^{\eps_g(z)}\pi_*(z)\qquad(z\in U).
\end{equation}
Both sides are continuous homomorphisms from \(U\) to \(Q\). On the right this uses the centrality
of \(\zeta\) and its order three. The two maps agree on \(g\) by \(E_m(g)=Xg\), and on all other
basis elements because \(E_m\) fixes them. This proves \eqref{eq:read} by topological generation.
The argument does not require \(E_m\) to induce an automorphism of \(Q\).

For \(z\in L\) we have \(E_m z E_m^{-1}\in L\). As \(\pi_*\) kills \(L\), equation~\eqref{eq:read}
gives \(\zeta^{\eps_g(z)}=1\), hence \(\eps_g(z)=0\).
Thus \(\eps_{a_m}\) vanishes on \(L\) for each \(m\ge1\), and \(\eps_{w_{-2}}\) vanishes on \(L\)
by \(E_0\). For \(z\in L\) and \(n\in\ZZ\) we have
\(\eps_{w_n}(z)=\eps_{w_{-2}}(r^{-n-2}zr^{n+2})=0\), since \(r\) normalizes \(L\). Invariance
under \(\rho\) gives the same conclusion for \(\eps_{w'_n}\) and \(\eps_{b_m}\). These are all the
coordinates of \(\mathcal V\) relative to \eqref{eq:basis}. Their kernels intersect in
\(\Phi(U)\), as required.
\end{proof}

\section{The topologically simple quotient}\label{sec:quotient}

\begin{prop}\label{prop:openquot}
Let \(K\) be a proper closed normal subgroup of \(G\). Set \(A=UK/K\), a compact open subgroup of
\(G/K\). The quotient map induces a topological isomorphism
\begin{equation}\label{eq:iso}
                  U/\Phi(U)\ \xrightarrow{\ \sim\ }\ A/\Phi(A).
\end{equation}
The continuous character \(\eta=(\psi_1)_5\) of \(U\) descends to \(A\) and takes value \(1\) on
\(XK\). Moreover, \(K\cap A_0=K\cap U\), and the compact open subgroup \(A_0K/K\) has a quotient
\(T\rtimes\cyc h\) of order \(729\).
\end{prop}
\begin{proof}
The surjection from \(U\) to \(A\) maps \(\Phi(U)\) onto \(\Phi(A)\). It maps cubes and
commutators onto all cubes and commutators in the image and is closed by compactness. Its kernel
satisfies \(K\cap U\le\Phi(U)\) by Theorem~\ref{thm:frattini}. This gives \eqref{eq:iso}, and
\(\eta(X)=1\) follows from the fifth coordinate in \eqref{eq:XY}. Since \(X=x^3\), if \(xK\)
belonged to \(A\), the character on \(A\) would vanish on \(XK\). Thus \(xK\notin A\). The
quotient \(A_0/U\) has order three and is generated by \(xU\). If \(K\cap A_0\) met a coset other
than \(U\), its projection onto \(A_0/U\) would be surjective, giving \(xK\in A\). Hence
\(K\cap A_0=K\cap U\), and this kernel is contained in \(\Phi(U)\le\ker\psi_1\). The map \(q\)
from Proposition~\ref{prop:chart} thus factors through the open subgroup \(A_0K/K\). It is this
compact open subgroup that has the finite quotient of order \(729\).
\end{proof}

\begin{prop}\label{prop:simple}
The group \(G\) has a maximal proper closed normal subgroup \(K\). The quotient \(S=G/K\) is a
compactly generated, second-countable, nondiscrete, noncompact, totally disconnected locally
compact Hausdorff group. It is topologically simple. On \(A=UK/K\) there is a continuous
surjective homomorphism
\[
                         \theta:A\twoheadrightarrow P
\]
with the following property. For every \(s\in S\) there exists an open subgroup \(V\le A\) with
\(sVs^{-1}\) open in \(A\) and \(\theta(sas^{-1})=\theta(a)\) for all \(a\in V\).
\end{prop}
\begin{proof}
Order the proper closed normal subgroups of \(G\) by inclusion. For a nonempty chain \((K_i)\),
the closure \(K'=\cl{\bigcup_iK_i}\) is normal. Since \(U\) is open,
\[
              K'\cap U=\cl{\textstyle\bigcup_i(K_i\cap U)}^{\,U}
                  \ \le\ \Phi(U)\ \le\ \ker\eta .
\]
The equality holds because open neighbourhoods in \(U\) are open in \(G\). For the inclusion,
apply Theorem~\ref{thm:frattini} separately to each \(K_i\). Since \(\ker\eta\) is closed and
\(\eta(X)=1\), the closure of the union avoids \(X\). Thus \(K'\) is still proper. The trivial
normal subgroup bounds the empty chain, since \(X\ne1\). Zorn's lemma gives a maximal proper
closed normal subgroup \(K\). By the correspondence for closed normal subgroups in a quotient,
\(S=G/K\) is nontrivial and topologically simple.

The quotient is Hausdorff and compactly generated. The image of \(U\) is compact and open because
the quotient map \(p:G\to S\) is open. It is profinite, being a pro-\(3\) quotient of \(U\). This
gives local compactness and total disconnectedness of \(S\). If \(S\) were discrete, it would be a
nontrivial continuous discrete quotient of \(G\), excluded by Proposition~\ref{prop:protect}. If
compact, it would be profinite and would have a nontrivial continuous finite quotient, again
impossible. The compact open subgroup \(A\) is second-countable since \(U\to A\) is an open
surjection. Compact generation makes \(S\) \(\sigma\)-compact. There are therefore only countably
many cosets of \(A\), since a compact subset meets only finitely many of them. Translating a
countable base of \(A\) gives a countable base of \(S\).

Finally \(\Theta\) factors through \(A\) by \eqref{eq:frattini}, giving the continuous surjection
\(\theta\). For \(s=p(g)\) take \(V=p(V_g)\), where \(V_g\) is the open subgroup in
Lemma~\ref{lem:charts}. Both \(V\) and its conjugate are open in \(A\). For \(a=p(z)\in V\) with
\(z\in V_g\), the lemma gives
\(\theta(sas^{-1})=\Theta(gzg^{-1})=\Theta(z)=\theta(a)\).
\end{proof}

The character \(\eta\) detects the survival of \(X\) uniformly on the compact open subgroup. An
abstract homomorphism \(S\to\FF\) cannot extend it, since every such homomorphism kills the cube
\(XK=(xK)^3\). The characters \(\lambda_m\), assembled in \(\theta\), have the simultaneous
compatibility of Proposition~\ref{prop:simple}. We now use this property to construct a global
character.

\section{From local characters to a dense normal subgroup of index three}\label{sec:global}

\begin{lem}\label{lem:global}
Let \(S_1\) be a separable topological group with an open subgroup \(A_1\) and a continuous
surjective homomorphism \(\vartheta:A_1\twoheadrightarrow P=\prod_{m\ge1}\FF\). Suppose that for
every \(s\in S_1\) there is an open subgroup \(V_s\le A_1\) such that \(sV_ss^{-1}\le A_1\) and
\(\vartheta(svs^{-1})=\vartheta(v)\) for every \(v\in V_s\). Then \(S_1\) admits an abstract
surjection onto \(\FF\) with dense kernel.
\end{lem}
\begin{proof}
Let \(\Gamma\) be the subgroup generated by a countable dense subset of \(S_1\). It is countable
and dense. Each open coset \(A_1s\) meets \(\Gamma\), so \(S_1=A_1\Gamma\). The space
\[
                            D_\Gamma=\vartheta(A_1\cap\Gamma)
\]
is a countable subgroup, hence a vector subspace of \(P\). It is dense by continuity and
surjectivity of \(\vartheta\), since \(A_1\cap\Gamma\) is dense in \(A_1\). Consider the
\emph{algebraic} quotient \(P/D_\Gamma\) and define
\begin{equation}\label{eq:globalmap}
       \Psi:S_1\longrightarrow P/D_\Gamma,\qquad
       \Psi(a\gamma)=\vartheta(a)+D_\Gamma\quad(a\in A_1,\ \gamma\in\Gamma).
\end{equation}
If \(a\gamma=a'\gamma'\), then \(a'^{-1}a=\gamma'\gamma^{-1}\in A_1\cap\Gamma\). Thus the
definition is independent of the representation.

Take \(a,b\in A_1\) and \(\gamma,\delta\in\Gamma\). By density, choose \(b_0\in A_1\cap\Gamma\) in
the open coset \(V_\gamma b\). Writing \(b_0=vb\) with \(v\in V_\gamma\) gives
\(bb_0^{-1}=v^{-1}\in V_\gamma\) and
\[
       (a\gamma)(b\delta)
       =\bigl(a\gamma(bb_0^{-1})\gamma^{-1}\bigr)
        \bigl(\gamma b_0\delta\bigr).
\]
The first factor lies in \(A_1\) and has value
\(\vartheta(a)+\vartheta(b)-\vartheta(b_0)\). The second factor belongs to \(\Gamma\). Since
\(\vartheta(b_0)\in D_\Gamma\), the map in \eqref{eq:globalmap} is a homomorphism. It is
surjective already on \(A_1\) and its kernel contains \(\Gamma\).

The space \(P\) is uncountable and \(D_\Gamma\) countable, so the quotient is a nonzero vector
space over \(\FF\). Choose a nonzero vector in it and extend this one-element set to an algebraic
basis. The linear functional that is \(1\) on this vector and \(0\) on the other basis elements is
onto. Its composition with \(\Psi\) is the required surjection. Its kernel is dense because it
contains \(\Gamma\).
\end{proof}

\begin{proof}[Completion of the proof of the main theorem]
Take the group \(S=G/K\) and compact open subgroup \(A=UK/K\) from Proposition~\ref{prop:simple}.
Second countability implies separability. The condition on the open subgroups \(V\) for \(\theta\)
is precisely the hypothesis of Lemma~\ref{lem:global}. This gives an abstract surjection
\(\chi:S\twoheadrightarrow\FF\). Its kernel is proper and normal, has index three by surjectivity
and is dense by the lemma. It is nontrivial because \(S\) is nondiscrete and Hausdorff.
Proposition~\ref{prop:simple} gives topological simplicity and compact generation of \(S\). This
yields the proposed affirmative answer to Problem 19.73.
\end{proof}

The argument also gives the cardinality of an abstract abelian quotient of \(S\). In
\eqref{eq:globalmap} we have \(|P/D_\Gamma|=2^{\aleph_0}\), since every coset is countable and
\(|P|=2^{\aleph_0}\). The last step selects an algebraic functional taking values in \(\FF\). The
choice of the maximal proper closed normal subgroup \(K\) and of the functional uses the axiom of
choice.

\section{Further properties of the group}\label{sec:consequences}

\subsection{Relator lengths}

A compact presentation of a locally compact group is an abstract presentation on a compact
generating set with uniformly bounded relator lengths. For a compactly generated group, this
property is independent of the choice of compact generating set \cite[Lemmas~3.2
and~3.3]{Cornulier}.

\begin{cor}\label{cor:presentation}
The group \(S\) in Proposition~\ref{prop:simple} is not compactly presented.
\end{cor}
\begin{proof}
Choose a finite set of symbols \(\Sigma\) whose images together with \(A\) generate \(S\). This is
possible by covering a compact generating set with finitely many cosets of \(A\). Adjoin to
\(\Sigma\) symbols for the images in \(S\) of a finite generating set of \(J\). On the abstract
free group on \(A\sqcup\Sigma\), consider the evaluation homomorphism \(\pi\) to \(S\) and the
weight homomorphism \(\omega\) to \(P\). The latter sends \(a\in A\) to \(\theta(a)\) and the
symbols in \(\Sigma\) to zero.

For each integer \(\ell\) the set
\[
       W_\ell=\{\omega(w)\mid \pi(w)=1,\ |w|\le\ell\}
\]
is finite. Fix a word pattern of length at most \(\ell\) by specifying the additional letters with
their signs and the positions occupied by letters of \(A\). An inverse in such a position can be
absorbed into the choice of \(a\in A\) without altering either its evaluation or its weight. With
\(j\) such positions the locus of relators is closed in the compact space \(A^j\), since it is the
identity fibre of the continuous evaluation map. We show that the weight is locally constant on
this locus.

Fix a relator \(w\) of the given pattern with letters \(a_1,\ldots,a_j\in A\). Let \(g_i\in S\) be
the evaluated prefix of the word preceding \(a_i\). Replace \(a_i\) by \(v_i a_i\), where
\(v_i\in V_{g_i}\) in the notation of Proposition~\ref{prop:simple}. For the resulting word
\(w'\), with indices in increasing order, we have
\[
                  \pi(w')\pi(w)^{-1}=\prod_{i=1}^{j}g_i v_i g_i^{-1}.
\]
The identity follows by telescoping the prefixes of the \emph{original} word. All factors on the
right lie in \(A\). If \(w'\) is again a relator, applying \(\theta\) and using its invariance on
\(V_{g_i}\) gives \(\sum_i\theta(v_i)=0\). This sum is \(\omega(w')-\omega(w)\). These
perturbations give a relative neighbourhood of \(w\). Compactness now implies that only finitely
many weights occur for each pattern. There are finitely many patterns, so \(W_\ell\) is finite.

For each \(m\ge1\) the image of \(c_{m,5}\) in \(S\) has two representatives. One is a word of
weight zero in the symbols for \(J\), the other a letter of \(A\) of weight \(\delta_m\) by
\eqref{eq:markers}. Multiplying the latter by the inverse of the former gives a relator of weight
\(\delta_m\). Since \(P\) is abelian, \(\omega\) is invariant under conjugation. If relators of
length at most \(\ell\) normally generated \(\ker\pi\), then \(\omega(\ker\pi)\) would lie in the
finite-dimensional span of \(W_\ell\). This contradicts the independence of the \(\delta_m\).
Duplicate symbols with the same image add only identification relators of length two. Independence
of the choice of compact generating set proves the claim.
\end{proof}

The weights also give a second construction of a dense normal subgroup of index three. Set
\(D=\omega(\ker\pi)=\bigcup_{\ell\ge0}W_\ell\). This countable subspace of \(P\) contains every
\(\delta_m\) and hence is dense. The weight of a word induces a surjection \(S\to P/D\) since two
words representing the same element differ by a relator. Its kernel \(N_D\) contains the images of
\(\Sigma\) and meets \(A\) in \(\theta^{-1}(D)\). This subgroup is dense in \(A\) because the
surjection \(\theta:A\to P\) between compact Hausdorff groups is open. It follows that
\(\cl{N_D}\) contains \(A\) and the images of \(\Sigma\), and hence equals \(S\). A nonzero
algebraic functional on \(P/D\) again yields a dense normal subgroup of index three.

\newpage
\subsection{A commensurated compact subgroup}

Two subgroups are commensurable if their intersection has finite index in both. For the class of
groups under consideration, Caprace, Reid and Willis \cite[Question~2 and Theorem~3.9]{CRW} relate
abstract simplicity to the following necessary condition, denoted by (S2). Every infinite compact
subgroup commensurated by the entire group must be open.

In \(S\) let \(M=\ker(\theta:A\to P)\). This compact subgroup has infinite index in \(A\), so it
is not open. Since \(\Theta(X)=0\), we have \(XK=(xK)^3\in M\). If \(XK\) had finite order \(d\),
then \((xK)^{3d}=1\). The finite order of \(xK\) would be a power of three since \(xK\) belongs to
the image of the pro-\(3\) group \(A_0\). By \eqref{eq:ninth} the following equality holds in
\(S\).
\[
                     (t^2K)(xK)(t^2K)^{-1}=(xK)^9.
\]
If \(xK\) had order \(3^n>1\), its ninth power would have strictly smaller order. Conjugacy would
force \(xK=1\), contrary to \(\eta(XK)=1\). Thus \(XK\) has infinite order.

For every \(s\in S\) the open subgroup \(V\) of Proposition~\ref{prop:simple} satisfies
\[
                         s(M\cap V)s^{-1}=M\cap sVs^{-1}.
\]
The common subgroup is open in both \(sMs^{-1}\) and \(M\), hence has finite index in each by
compactness. Thus \(M\) is commensurated by \(S\). The group fails (S2), in agreement with the
dense normal subgroup constructed in Section~\ref{sec:global}.

\phantomsection

\addcontentsline{toc}{section}{\refname}
\begingroup
\small
\begin{thebibliography}{9}
\setlength{\itemsep}{.45em plus .15em minus .15em}
\bibitem{BEW}
Y.~Barnea, M.~Ershov and T.~Weigel,
\emph{Abstract commensurators of profinite groups},
Trans. Amer. Math. Soc. \textbf{363} (2011), 5381--5417.
\doi{10.1090/S0002-9947-2011-05295-5}.

\bibitem{CM}
P.-E.~Caprace and N.~Monod,
\emph{Decomposing locally compact groups into simple pieces},
Math. Proc. Cambridge Philos. Soc. \textbf{150} (2011), 97--128.
\doi{10.1017/S0305004110000368}.

\bibitem{CRW}
P.-E.~Caprace, C.~D.~Reid and G.~A.~Willis,
\emph{Locally normal subgroups of totally disconnected groups. Part II:
Compactly generated simple groups},
Forum Math. Sigma \textbf{5} (2017), e12.
\doi{10.1017/fms.2017.8}.

\bibitem{Cornulier}
Y.~de Cornulier, \emph{Compactly presented groups},
preprint (2010).
\href{https://arxiv.org/abs/1003.3959}{arXiv:1003.3959}.

\bibitem{Kourovka}
E.~I.~Khukhro and V.~D.~Mazurov (eds.),
\emph{The Kourovka Notebook. Unsolved Problems in Group Theory},
no.~21, Sobolev Institute of Mathematics, Novosibirsk, 2026.
\href{https://kourovkanotebookorg.wordpress.com/wp-content/uploads/2026/12/21tkt-2.pdf}{Update of 14 December 2026}, Problem~19.73, p.~154.

\bibitem{Ribes}
L.~Ribes, \emph{Introduction to profinite groups},
\href{https://math.uni.lu/wiese/galois/Ribes-2.pdf}{Lecture~2},
Winter School on Galois Theory, Luxembourg, 2012.

\bibitem{RZ}
L.~Ribes and P.~Zalesskii, \emph{Profinite Groups}, 2nd ed.,
Ergebnisse der Mathematik und ihrer Grenzgebiete, 3rd series, vol.~40,
Springer, Berlin, 2010. \doi{10.1007/978-3-642-01642-4}.

\bibitem{SerreCD}
J.-P.~Serre, \emph{Sur la dimension cohomologique des groupes profinis},
Topology \textbf{3} (1965), 413--420.
\doi{10.1016/0040-9383(65)90006-6}.

\bibitem{Trees}
J.-P.~Serre, \emph{Trees}, translated by J.~Stillwell,
Springer, Berlin, 1980. \doi{10.1007/978-3-642-61856-7}.
\end{thebibliography}
\endgroup
\end{document}